\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\Ehat}{\widehat E}
\newcommand{\Etil}{\widetilde E}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Dh}{D^{\flat}}
\newcommand{\leanurl}{\url{https://github.com/telaviv/beta-4-22-irrationality}}
\newcommand{\leancommit}{\texttt{1874cca}}

\begin{document}

\hypersetup{pdftitle={One of beta(4), beta(6), ..., beta(22) is irrational},pdfauthor={Shawn Krisman}}
\title[One of $\beta(4),\dots,\beta(22)$ is irrational]{One of $\beta(4),\beta(6),\dots,\beta(22)$ is irrational}

\author{Shawn Krisman}

\subjclass[2020]{Primary 11J72; Secondary 11M06, 11Y60, 03B35}
\keywords{irrationality, Dirichlet beta function, Dirichlet $L$-values, Hankel determinants, Pearson equation,
linear forms, Lean}

\begin{abstract}
Let $\beta(s)=\sum_{k\ge0}(-1)^k(2k+1)^{-s}$ be the Dirichlet beta function. We prove that at least one of the ten
numbers $\beta(4),\beta(6),\dots,\beta(22)$ is irrational. Windows that contain Catalan's constant $\beta(2)$ are
classical; for windows starting at $\beta(4)$, the shortest one previously claimed was $\beta(4),\dots,\beta(32)$, in an
unrefereed preprint, and the shortest formally verified one was $\beta(4),\dots,\beta(36)$. The proof transfers
Davidson's recent Hankel-minor method for odd zeta values to the character $\chi_{-4}$. A single linear form is replaced
by large minors of a Hankel matrix of linear forms in $1,\beta(4),\dots,\beta(22)$; a twisted Pearson difference
equation selects a nonzero minor; and a contour-integral upper bound is played against a prime-by-prime lower bound for
its denominators. The twist brings half-integer poles, an alternating sum, a Pearson identity in which a sum replaces a
difference, and a $2$-adic loss of $12C\log2$ per $M^2$ that is not present for $\zeta$. Two features make the window
short. Integer zeros of full order run through the pole region, which gives a simple rule for the good residue classes
at odd primes. The kernel $\pi/\sin\pi z$ decays only like $e^{-\pi|\operatorname{Im}z|}$, half the rate of the zeta
kernel, so the integration rays should be taken nearly parallel to the real axis; this gains about $2.4$ per $M^2$. The
final inequality holds with a margin of $0.37$ per $M^2$, by exact rational and interval certificates. The whole
proof, certificates included, is formalised in Lean~4 with Mathlib and uses only the standard axioms. We also give
numerical evidence that the window $\beta(4),\dots,\beta(20)$ is out of reach of this construction.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The Dirichlet beta function is the $L$-function of the nontrivial character $\chi_{-4}$ modulo $4$,
\[
  \beta(s)=L(s,\chi_{-4})=\sum_{k\ge0}\frac{(-1)^k}{(2k+1)^s}\qquad(\operatorname{Re}s>0).
\]
Its values at odd positive integers are rational multiples of powers of $\pi$; for instance $\beta(1)=\pi/4$ and
$\beta(3)=\pi^3/32$. Its values at even integers are the analogues of the odd zeta values. The first of them is Catalan's
constant $G=\beta(2)$.

\begin{theorem}\label{thm:main}
At least one of the ten numbers $\beta(4),\beta(6),\beta(8),\dots,\beta(22)$ is irrational.
\end{theorem}

Theorem~\ref{thm:main} is proved in Lean~4 with Mathlib (Section~\ref{sec:lean}); the formal proof uses only the
standard axioms, and the Lean kernel checks all numerical certificates.

\subsection*{Context}
After Ap\'ery's proof that $\zeta(3)$ is irrational, Ball and Rivoal \cite{BR01} showed that infinitely many odd zeta
values are irrational, and Zudilin \cite{Zud01} that one of $\zeta(5),\zeta(7),\zeta(9),\zeta(11)$ is irrational. The
analogous results for $\beta$ concern windows of even values. Rivoal and Zudilin \cite{RZ03} proved that one of
$\beta(2),\beta(4),\dots,\beta(14)$ is irrational; Zudilin \cite{Zud19} shortened this to $\beta(2),\dots,\beta(12)$, and
Lai and Zhou \cite[Thm.~6.1]{LZ} to $\beta(2),\dots,\beta(10)$. Fischler \cite{Fis20} gives lower bounds for the
number of irrational values of fixed parity among the first $s$ values of Dirichlet $L$-functions, and Kumar and Tosi
\cite{KT26} for real characters.

Every explicit window in the papers just cited contains $\beta(2)=G$. Such a statement is empty once $G$ is known to be
irrational, and the irrationality of $G$ has recently been claimed with a formal proof \cite{OAI26}. For the higher
values one therefore wants windows that start at $\beta(4)$. In this direction we proved, with a Lean~4 proof, that one
of $\beta(4),\dots,\beta(36)$ is irrational \cite{KriB36}, by a Ball--Rivoal construction with a second derivative. An
unrefereed and mostly AI-generated preprint \cite{Twin32} claims one of $\beta(4),\dots,\beta(32)$; another, by the
same author, claims one of $\beta(4),\dots,\beta(54)$ and windows of the form $\beta(m+1),\dots,\beta(19m-1)$
\cite{Twin54}. These use a single linear form. Theorem~\ref{thm:main} has ten values; in the window language it removes five values from \cite{Twin32}
and seven from \cite{KriB36}.

\subsection*{The method}
In a recent preprint whose headline result is a new proof that $\zeta(5)$ is irrational, Davidson \cite{Dav26}
introduced a new way to use the Ball--Rivoal linear forms for odd zeta values. A
rational weight $w(x)$ with an integer zero block and several pole blocks defines a family of linear forms
$F(P)=\sum_m[u^h]\,w(m+u)P((m+u)^2)$ in $1$ and a window of zeta values, one for each polynomial $P$. Instead of one
form, Davidson takes a $K\times K$ minor $\Delta$ of the Hankel matrix $\bigl(F(E_iE_j)\bigr)_{i,j<N}$ with $K$ of the
order of the degree of $w$. Under the hypothesis that all values in the window are rational, $\Delta$ is a rational
number, and three estimates of size $\exp(O(M^2))$ conflict:
\begin{itemize}
\item a \emph{rank lemma}, from a Pearson difference equation for $w$, shows that some such minor is nonzero;
\item a \emph{contour bound} gives $\log|\Delta|\le M^2\cA+o(M^2)$;
\item a \emph{prime-by-prime lower bound} for the denominators gives $\log|\Delta|=\sum_pv_p(\Delta)\log p\ge
M^2\cP-o(M^2)$.
\end{itemize}
If $\cP>\cA$ one gets a contradiction. Davidson obtained in this way that one of $\zeta(7),\zeta(9),\zeta(11),\zeta(13)$
is irrational, among other windows; a companion paper \cite{DR26} uses the same machine for the irrationality measure
of $\zeta(3)$. Both constants $\cA$ and $\cP$ come from finite optimisation problems, which are certified by exact
rational and interval computations.

This paper adapts the method to $\chi_{-4}$. The framework---Hankel minors, the Pearson rank lemma with its truncated
Hankel extension, the dual-price form of the $p$-adic class bound and the root-measure contour bound---is Davidson's,
and we follow \cite{Dav26} closely wherever the argument transfers verbatim. The following ingredients are new.
\begin{enumerate}
\item \emph{The twisted weight} (Section~\ref{sec:construction}). Poles at half-integers, an integer zero block of order
$t=h+1$ that runs through the whole pole region, and an alternating sum produce exactly the values
$\beta(4),\dots,\beta(q+2)$; $\beta(2)$ and the odd values cancel.
\item \emph{The twisted Pearson identity and the classification of its finite solutions}
(Section~\ref{sec:rank}). The alternating sum telescopes a \emph{sum} $T(x+1)+T(x)$, which forces an extra factor
$z(z+1)$ in the Pearson polynomial. The finite solutions have dimension $q/2$ and are spanned by the $\beta$ pieces
alone; unlike the zeta case, there are no extra kernel directions. Independence of the rational piece is proved by an
exact seed and an endpoint transport.
\item \emph{Arithmetic} (Section~\ref{sec:arith}). Because the integer zeros have full order at every $|m|\le b$, a
residue class at an odd prime is good as soon as it contains at most one pole position, by a swap identity
(Lemma~\ref{lem:swap}). At $p=2$ the half-integer poles cost at most $4tC\log2$ per $M^2$, and our exact computations indicate that this
is sharp.
\item \emph{The ray slope} (Section~\ref{sec:analytic}). The $\beta$ kernel
$\frac1{h!}\frac{d^h}{dz^h}\frac{\pi}{\sin\pi z}$ decays like $e^{-\pi|\operatorname{Im}z|}$, while the zeta kernel decays
like $e^{-2\pi|\operatorname{Im}z|}$. Rays $z=b+\frac12+M(\eta\pm i)y$ with slope $\eta=6$, almost parallel to the real
axis, therefore beat Davidson's $\eta=3/5$ by about $2.4$ per $M^2$. For zeta the same change gains almost nothing.
\item \emph{A complete formal proof} (Section~\ref{sec:lean}), with all certificates checked by the Lean kernel and no
additional axioms.
\end{enumerate}

For the parameters of Section~\ref{sec:proof} the certified constants are
\[
  \cP_{\mathrm{odd}}\ge-43.5505,\qquad \cP_2=-12C\log2\ge-22.4164,\qquad \cA\le-66.3415,
\]
so $\cP_{\mathrm{odd}}+\cP_2-\cA\ge0.3747$ with the exact values (Table~\ref{tab:numbers}). Section~\ref{sec:limit} explains why the method,
as far as we can see, stops at $\beta(22)$: the window $\beta(4),\dots,\beta(20)$ misses by about $2.4$ per $M^2$ in our
searches, and still by about $1$ under an idealised analytic bound. These statements are numerical and heuristic, not
theorems.

\subsection*{Status of the text}
The formal proof is complete, so Theorem~\ref{thm:main} does not depend on the text below. The text is written to be
read independently. It gives complete proofs of the ingredients that are new, in particular the expansion
(Proposition~\ref{prop:expansion}), the Pearson identity (Lemma~\ref{lem:pearson}), the classification
(Proposition~\ref{prop:classify}), the transport (Lemma~\ref{lem:indep}) and the swap and flat rules
(Lemmas~\ref{lem:swap} and~\ref{lem:flat}). For steps that carry over from \cite{Dav26} with only notational changes,
namely the truncated Hankel extension, the dual-price assembly, Stirling bookkeeping and the root-measure contour
bound, it gives statements and the essential estimates, and it says so where it does. Lemma~\ref{lem:small} (small
primes) has a short complete proof. Lemma~\ref{lem:two} ($p=2$) and the derivation of the cell inequality
\eqref{eq:cell} from Proposition~\ref{prop:local} are sketched; the formal proof establishes both
(\texttt{Arith.twoAdic}, \texttt{Arith.oddSum}).

\subsection*{Notation}
Throughout, $h=2$ and $t=h+1=3$. We write $v_p$ for the $p$-adic valuation on $\QQ$, $[u^k]f$ for the coefficient of $u^k$
in a Laurent expansion, and $f(u)\ll g(u)$ or $f=O(g)$ with constants that depend only on the fixed parameters below.
The parameter $n\to\infty$ is the scaling variable and $M=1000n$.

\section{The construction}\label{sec:construction}

\subsection{The twisted weight}
Let $q$ be an even positive integer and let $b\ge a_1\ge a_2\ge\dots\ge a_q\ge1$ be integers. Put
\[
  D_b(x)=\prod_{j=-b}^{b}(x+j),\qquad \Dh_a(x)=\prod_{j=0}^{a-1}\Bigl(x^2-\bigl(j+\tfrac12\bigr)^2\Bigr),\qquad
  \cN=\frac{\prod_{i=1}^q(2a_i)!}{\bigl((2b+1)!\bigr)^t},
\]
and
\begin{equation}\label{eq:weight}
  w(x)=\cN\,\frac{D_b(x)^t}{\prod_{i=1}^{q}\Dh_{a_i}(x)},\qquad
  \omega=\sum_{i=1}^qa_i-tb .
\end{equation}
The following properties are immediate.
\begin{itemize}
\item $D_b$ is odd and $\Dh_a$ is even, so $w$ is odd ($t$ is odd), and $\deg w=t(2b+1)-2\sum_ia_i=t-2\omega$.
\item $w$ has a zero of order $t$ at \emph{every} integer $m$ with $|m|\le b$, including the integers inside the pole
region.
\item The poles of $w$ are at the half-integers $x_0=c+\frac12$ ($c\in\ZZ$) with $|x_0|<a_1$; the pole at $x_0$ has order
$\mu(x_0)=\#\{i:|x_0|<a_i\}\le q$.
\end{itemize}
The second property is the mechanism of Zudilin \cite{Zud19} and Lai--Zhou \cite{LZ} (zeros of full order through the pole
region); in Davidson's zeta weight the integer zeros inside the pole blocks have reduced (possibly negative) order, because
they meet the integer poles.
The normalisation $\cN$ is chosen so that the $p$-adic bookkeeping of Section~\ref{sec:arith} starts from $v_p=0$ for
large primes; any nonzero constant would give the same final inequality, since rescaling changes both sides of it by the
same amount.

For a polynomial $P\in\CC[Y]$ put $R_P(x)=w(x)P(x^2)$. We say that $P$ is \emph{in range} if $\deg R_P\le-1$, that is
$2\deg P\le2\omega-t-1$. For such $P$ define
\begin{equation}\label{eq:F}
  F(P)=\sum_{m>b}(-1)^m\,[u^h]\,R_P(m+u)=\sum_{m>b}(-1)^m\,\frac{R_P''(m)}{2}.
\end{equation}
The series converges absolutely, because $R_P''(m)=O(m^{-3})$.

\subsection{The expansion}
If $P$ is in range, $R_P$ has no polynomial part and
\begin{equation}\label{eq:pf}
  R_P(x)=\sum_{x_0}\sum_{l=1}^{\mu(x_0)}\vartheta_{x_0,l}(P)\,(x-x_0)^{-l},
\end{equation}
where $x_0$ runs over the poles. For every $P\in\CC[Y]$, in range or not, we define $\vartheta_{x_0,l}(P)$ as the coefficient
of $(x-x_0)^{-l}$ in the Laurent expansion of $R_P$ at $x_0$. Let $\beta_k(s)=\sum_{0\le l<k}(-1)^l(2l+1)^{-s}$ be the partial
sums of $\beta(s)$, and define linear functionals on $\CC[Y]$ by
\begin{align}
  c_s(P)&=2^s\binom{s-1}{2}\sum_{x_0=c+\frac12}(-1)^{c+1}\vartheta_{x_0,s-2}(P)\qquad(3\le s\le q+2),\label{eq:cs}\\
  r(P)&=-\sum_{x_0=c+\frac12}\ \sum_{l=1}^{\mu(x_0)}\binom{l+1}{2}\vartheta_{x_0,l}(P)\sum_{c<m\le b}(-1)^m(m-x_0)^{-l-2}.
  \label{eq:r}
\end{align}
If $P$ has rational coefficients, so do $r(P)$ and all $c_s(P)$.

\begin{proposition}\label{prop:expansion}
For every $P$ in range,
\[
  F(P)=r(P)+\sum_{j=2}^{q/2+1}c_{2j}(P)\,\beta(2j),
\]
and $c_s=0$ identically for odd $s$. In particular $\beta(2)$ does not occur, and for $q=20$ the values that occur are
$\beta(4),\beta(6),\dots,\beta(22)$.
\end{proposition}

\begin{proof}
Since $h=2$, $[u^2](m+u-x_0)^{-l}=\binom{l+1}{2}(m-x_0)^{-l-2}$. For $x_0=c+\frac12$ and $m>b$ write $m-x_0=k+\frac12$ with
$k=m-c-1\ge b-c\ge0$; the inequality holds because $c<a_1\le b$. Then
\begin{equation}\label{eq:tail}
\begin{split}
  \sum_{m>b}(-1)^m(m-x_0)^{-s}&=(-1)^{c+1}2^s\sum_{k\ge b-c}\frac{(-1)^k}{(2k+1)^s}\\
  &=(-1)^{c+1}2^s\bigl(\beta(s)-\beta_{b-c}(s)\bigr),
\end{split}
\end{equation}
and $(-1)^{c+1}2^s\beta_{b-c}(s)=\sum_{c<m\le b}(-1)^m(m-x_0)^{-s}$. Inserting \eqref{eq:pf} into \eqref{eq:F} (all sums
are finite or absolutely convergent) gives the formula with $c_s$ and $r$ as above, with $s=l+2$ running from $3$ to
$q+2$.

Since $R_P$ is odd, $\vartheta_{-x_0,l}=(-1)^{l+1}\vartheta_{x_0,l}$. The pole $-x_0$ is $c'+\frac12$ with $c'=-c-1$, and
$(-1)^{c'+1}=-(-1)^{c+1}$. So the contributions of $x_0$ and $-x_0$ to $c_s$ are
$(-1)^{c+1}\vartheta_{x_0,l}\bigl(1-(-1)^{l+1}\bigr)$ up to a common factor, which vanishes for odd $l$, that is for odd $s$.
The smallest $s$ is $l+2=3$, so $\beta(2)$ never occurs.
\end{proof}

\begin{remark}
In Davidson's zeta construction the parity of the weight removes the zeta values of one parity from the linear forms.
Here it removes the odd beta values $\beta(3),\beta(5),\dots$ (which are rational multiples of odd powers of $\pi$),
and the absence of $\beta(2)$ comes from $h=2$: the smallest exponent produced by $[u^2]$ is $3$.
\end{remark}

\subsection{The Hankel matrix}
Let
\begin{equation}\label{eq:Ehat}
  \Ehat_i(Y)=\frac1{(2i)!}\prod_{a=0}^{i-1}\Bigl(Y-\bigl(a+\tfrac12\bigr)^2\Bigr),\qquad
  \Ehat_i(x^2)=\binom{x+i-\frac12}{2i}.
\end{equation}
In particular $\Ehat_i(x_0^2)\in\ZZ$ for every half-integer $x_0$. For $N'\ge1$ with $\Ehat_i\Ehat_j$ in range for all
$i,j<N'$, let
\[
  H=\bigl(F(\Ehat_i\Ehat_j)\bigr)_{0\le i,j<N'} .
\]
If all of $\beta(4),\dots,\beta(q+2)$ are rational, then by Proposition~\ref{prop:expansion} every entry of $H$ is a
rational number.

\subsection{The parameters}\label{sec:params}
For Theorem~\ref{thm:main} we take $q=20$, so that the window is $\beta(4),\dots,\beta(22)$, and
\[
\begin{split}
  (A_1,\dots,A_{20})=(&557^4,556^4,555^2,549,537,525,514,\\
  &507,499,491,476,460,443),
\end{split}
\]
where exponents denote multiplicities. For $n\ge1$ let
\[
  M=b=1000n,\quad a_i=A_in,\quad \omega=7563n,
\]
\[
  C=\tfrac{539}{200},\quad N'=\lfloor CM\rfloor=2695n,\quad K=N'-\kappa,
\]
with $\kappa=6$. We write $\alpha_i=A_i/1000=a_i/M\in[0.443,0.557]$. Then $\deg R_P\le t-2\omega+4(N'-1)\le3-4346n$ for
$P=\Ehat_i\Ehat_j$ with $i,j<N'$, so all these products are in range. The numbers $d=12$ and $\kappa=\lfloor d/2\rfloor$
come from the Pearson operator in Section~\ref{sec:rank}. The profile was found by a numerical search over monotone
profiles; nothing below depends on how it was found.

\section{A twisted Pearson equation and a nonzero minor}\label{sec:rank}

In this section $q$, $b$ and $a_1,\dots,a_q$ are as in Section~\ref{sec:construction}, with $1\le a_i\le b$; the
specialisation to Section~\ref{sec:params} is made at the end. We use the variable $z=2x$ and $X=z^2=4Y$.

\subsection{The Pearson identity}
Put
\[
  B(z)=z(z+1)(z+2b+2)^t\prod_{i=1}^q(z-2a_i+1),
\]
\[
  (\cD p)(z^2)=\frac{B(z)\,p\bigl((z+1)^2\bigr)-B(-z)\,p\bigl((z-1)^2\bigr)}{z}\qquad(p\in\CC[X]).
\]
The numerator is odd in $z$, so $\cD p$ is a polynomial in $X=z^2$. Since $\deg B=q+t+2$ is odd and $B$ is monic, the
leading terms add up: $\cD(X^j)=2X^{j+d}+(\text{lower terms})$ with
\[
  d=\frac{q+t+1}{2}.
\]
For $q=20$ this is $d=12$, and we put $\kappa=\lfloor d/2\rfloor=6$.

\begin{lemma}[twisted Pearson identity]\label{lem:pearson}
Let $T(x)=\dfrac{w(x)}{2x}\,B(-2x)\,p\bigl((2x-1)^2\bigr)$. Then, as rational functions of $x$,
\[
  w(x)\,(\cD p)(4x^2)=-\bigl(T(x+1)+T(x)\bigr).
\]
Consequently:
\begin{enumerate}
\item[(a)] $c_s\bigl((\cD p)(4Y)\bigr)=0$ for every $p\in\CC[X]$ and every $s$;
\item[(b)] if $Y\mapsto(\cD p)(4Y)$ is in range, then $F\bigl((\cD p)(4Y)\bigr)=0$ and $r\bigl((\cD p)(4Y)\bigr)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
From $D_b(x+1)/D_b(x)=(x+b+1)/(x-b)$ and $\Dh_a(x+1)/\Dh_a(x)=(x+a+\frac12)/(x-a+\frac12)$,
\[
  \frac{w(x+1)}{w(x)}=\Bigl(\frac{x+b+1}{x-b}\Bigr)^{t}\prod_i\frac{x-a_i+\frac12}{x+a_i+\frac12}
  =-\frac{x+1}{x}\cdot\frac{B(2x)}{B(-2x-2)},
\]
where the last equality uses that $t$ is odd and $q$ is even. Hence $\frac{w(x)}{2x}B(2x)p((2x+1)^2)=-T(x+1)$, and the
identity follows from the definition of $\cD p$ at $z=2x$.

(a) The Laurent coefficient of $T(x+1)$ at $c+\frac12$ is that of $T$ at $(c+1)+\frac12$, and the sign in \eqref{eq:cs}
changes from $(-1)^{c+1}$ to $(-1)^{c+2}$ between these two points. Summing over all half-integers (finitely many terms are
nonzero), the contributions of $T(x)$ and $T(x+1)$ to $c_s(w\cdot\cD p)$ cancel. This is an identity of Laurent
coefficients and needs no convergence.

(b) The function $T$ is regular at every integer $m>b$, and $\deg T=\deg\bigl(w\cdot(\cD p)(4x^2)\bigr)\le-1$, so
$[u^2]T(N+u)\to0$. The alternating sum in \eqref{eq:F} telescopes:
$F\bigl((\cD p)(4Y)\bigr)=(-1)^{b}[u^2]T(b+1+u)$. The factor $(z+2b+2)^t$ of $B$ gives $T$ a zero of order $t=3>2$ at
$x=b+1$, so this vanishes. With (a) and Proposition~\ref{prop:expansion} we get $r\bigl((\cD p)(4Y)\bigr)=0$.
\end{proof}

The zeta version of Lemma~\ref{lem:pearson} \cite[\S2.5]{Dav26} telescopes a difference $T(x+1)-T(x)$. Here the sign
$(-1)^m$ turns it into a sum, and the factor $z(z+1)$ of $B$ is what makes the parities match ($w$ is odd).

\subsection{Finite Pearson solutions}
A linear functional $U$ on $\CC[z]$ is \emph{finite} if $U(g\,f)=0$ for all $f$, for some nonzero $g\in\CC[z]$.
Equivalently, $U=\sum_{s\in S}J_s$ for a finite set $S\subset\CC$ and jets $J_s(f)=\lambda_s\bigl(f(s+u)\bigr)$, where
$\lambda_s$ is a linear functional on $\CC[u]$ that kills $u^N\CC[u]$ for some $N$; the \emph{order} of $\lambda_s$ is the
least such $N$. A \emph{finite Pearson solution} is a finite $U$ with
\begin{equation}\label{eq:finitepearson}
  U\bigl(f(-z)\bigr)=-U\bigl(f(z)\bigr),\qquad U\bigl(B(z)\,p((z+1)^2)\bigr)=0\quad(f\in\CC[z],\ p\in\CC[X]).
\end{equation}
Its \emph{restriction} is the functional $X^j\mapsto U(z^{2j+1})$ on $\CC[X]$.

\begin{proposition}\label{prop:classify}
The finite Pearson solutions form a space of dimension at most $q/2$.
\end{proposition}

\begin{proof}
Let $\sigma(z)=-z$ and $\rho(z)=-2-z$. The $\rho$-invariant polynomials are exactly the $p((z+1)^2)$, so the second
condition in \eqref{eq:finitepearson} says that $BU:f\mapsto U(Bf)$ is $\rho$-odd. Writing both conditions locally and
combining them gives, for every $s\in\CC$ and $g\in\CC[u]$,
\begin{equation}\label{eq:translation}
  \lambda_{-s}\bigl(g(-u)\bigr)=-\lambda_s\bigl(g(u)\bigr),\qquad
  \lambda_{s+2}\bigl(B(-2-s-u)\,g(u)\bigr)=\lambda_s\bigl(B(s+u)\,g(u)\bigr).
\end{equation}
If $\lambda_s\ne0$ and $B(s)\ne0$, the right side is a nonzero functional of $g$, so $\lambda_{s+2}\ne0$; if
$\lambda_{s+2}\ne0$ and $B(-2-s)\ne0$, then $\lambda_s\ne0$. So the support of $U$ is a union of chains
$s_0,s_0+2,\dots,s_1$ whose top $s_1$ is a root of $B$ and whose bottom $s_0$ satisfies $B(-s_0)=0$. The roots of $B$
are $0$, $-1$, $-2b-2$ and the odd numbers $2a_i-1\ge1$.

\emph{Even support.} Tops lie in $\{0,-2b-2\}$ and bottoms in $\{0,2b+2\}$, so the only possible chain is $\{0\}$. Then
\eqref{eq:translation} at $s=-2$ gives $\lambda_0(B(-u)g(u))=0$, and $B(-u)=u\cdot(\text{unit})$, so $\lambda_0$ has order
$\le1$, that is $\lambda_0(g)=c\,g(0)$. Oddness at $s=0$ gives $c=-c$. So $U$ has no even support.

\emph{Odd support.} Tops lie in $\{-1\}\cup\{2a_i-1\}$ and bottoms in $\{1\}\cup\{1-2a_i\}$, so every chain passes
through $1$ or through $-1$. For odd $s\ge1$, $-2-s\le-3$ is not a root of $B$, so by \eqref{eq:translation}
$\lambda_1$ determines $\lambda_3,\lambda_5,\dots$, and by oddness it determines $\lambda_{-1},\lambda_{-3},\dots$. Thus
$U\mapsto\lambda_1$ is injective. Iterating \eqref{eq:translation} from $s=1$ to beyond $2a_1-1$, where $\lambda$
vanishes, gives $\lambda_1\bigl(\Pi(u)g(u)\bigr)=0$ for all $g$, with $\Pi(u)=\prod_{s\text{ odd},\,1\le s\le2a_1-1}B(s+u)$.
Each $i$ contributes exactly one simple factor $u$ to $\Pi$ (at $s=2a_i-1$), and no other factor vanishes at $u=0$, so
$\Pi$ has order $q$ at $0$ and $\lambda_1$ has order at most $q$.

Finally use the fixed point $-1$ of $\rho$. The component of $BU$ at $-1$ is $\Phi(g)=\lambda_{-1}(B(-1+u)g(u))$, and
$\rho$-oddness says $\Phi(g(-u))=-\Phi(g(u))$. By oddness of $U$, $\Phi(g)=-\Psi(g(-u))$ with
$\Psi(g):=\lambda_1\bigl(B(-1-u)g(u)\bigr)$; so $\Psi$ is odd: $\Psi(u^{2k})=0$ for all $k$. Now $B(-1-u)=u\,W(u)$ with
$W(0)\ne0$, so $\Psi$ determines $\lambda_1$ on $u\CC[u]$. Since $\lambda_1$ kills $u^q\CC[u]$, $\Psi$ is determined by
$\Psi(u^k)$ for $k\le q-2$, and only the odd $k$ count: that is $q/2-1$ numbers. Together with $\lambda_1(1)$ this
gives at most $q/2$ parameters.
\end{proof}

\begin{lemma}\label{lem:betapieces}
For $3\le s\le q+2$ let $U_s(f)=c_s(P_f)$, where $P_f(Y)$ is the polynomial with
$P_f(z^2/4)=\bigl(f(z)-f(-z)\bigr)/(2z)$. Then $U_s$ is a finite Pearson solution, and its restriction is
$X^j\mapsto c_s\bigl((4Y)^j\bigr)$.
\end{lemma}

\begin{proof}
$U_s$ is odd by construction. It is finite, because $c_s$ is a linear combination of Laurent coefficients of $R_P$ at
finitely many poles, and these vanish when $P(x^2)$ is divisible by a high power of $\prod_i\Dh_{a_i}(x)$. For
$f=B(z)p((z+1)^2)$ we have $P_f(Y)=\frac12(\cD p)(4Y)$, so the Pearson condition is Lemma~\ref{lem:pearson}(a).
For $f=z^{2j+1}$, $P_f=(4Y)^j$.
\end{proof}

\subsection{Independence of the rational piece}
For a linear functional $L$ on $\CC[Y]$ write $\underline L=\bigl(L((4Y)^j)\bigr)_{0\le j<d}\in\CC^d$ for its vector of
initial moments in the variable $X=4Y$.

\begin{lemma}\label{lem:indep}
For the parameters of Section~\ref{sec:params} and every $n\ge1$, the $q/2+1=11$ vectors
$\underline r,\underline c_4,\underline c_6,\dots,\underline c_{22}\in\CC^{12}$ are linearly independent.
\end{lemma}

\begin{proof}
The vectors depend on $(b;a_1,\dots,a_q)$; we move from a seed to the target by elementary steps that preserve
independence. The proof follows Davidson's endpoint argument \cite[\S2.5]{Dav26}, with a new seed and new $b$-steps.

\emph{Transport.} Each of the eleven functionals kills $(\cD1)(4Y)$ (Lemma~\ref{lem:pearson}), a polynomial of degree
exactly $d$, so their values in degree $d$ are determined by their initial moments. In other words, restricted to
$\CC[X]_{\le d}$ they factor through $\CC[X]_{\le d}/\CC\cdot\cD1$, which is isomorphic as a vector space to
$\CC[X]/(\cD1)$, and the initial moments are coordinates on such functionals. If the weight $w$ is replaced by $w\cdot(x^2-y_0)$ (up to a constant),
every functional $L$ is replaced by $P\mapsto L((Y-y_0)P)$, so the eleven vectors are transformed by the same linear map,
multiplication by $X-4y_0$ on $\CC[X]/(\cD1)$. This map is invertible if and only if $(\cD1)(4y_0)\ne0$. Here $\cD$ is the
operator of the smaller weight $w$.

\emph{$a$-steps.} Raising $a_i$ from $a-1$ to $a$ (with $2\le a\le b$) multiplies the weight by
$(x^2-(a-\frac12)^2)^{-1}$, so we compare with the weight $w$ in which $a_i=a$ and $y_0=(a-\frac12)^2$, $z=2a-1$. Since
$B(2a-1)=0$, $(\cD1)(z^2)=-B(-z)/z$, which is a nonzero multiple of
$(2-2a)(2b+3-2a)^t\prod_j(2-2a-2a_j)\ne0$ for $a\ge2$. The degenerate step between $a=1$ and $a=0$ is never used.

\emph{$b$-steps.} Raising $b$ to $b+1$ multiplies the weight by $(x^2-(b+1)^2)^t$. We make it in three sub-steps through
the weights $w\cdot(x^2-(b+1)^2)^j$, $j=0,1,2,3$, all summed over $m>b$. The weight with exponent $j$ satisfies
Lemma~\ref{lem:pearson} with $B^{(j)}(z)=z(z+1)(z+2b+2)^{t-j}(z+2b+4)^j\prod_i(z-2a_i+1)$, of the same degree, and the
boundary term at $m=b+1$ still vanishes to order $t$. With $y_0=(b+1)^2$, $z=2b+2$, and $B^{(j)}(-2b-2)=0$ for $j<t$,
\[
\begin{split}
  (\cD^{(j)}1)\bigl((2b+2)^2\bigr)&=\frac{B^{(j)}(2b+2)}{2b+2}\\
  &=(2b+3)(4b+4)^{t-j}(4b+6)^{j}\prod_i(2b+3-2a_i)\ne0,
\end{split}
\]
because $2b+3-2a_i$ is odd. At $j=t$ the weight has a zero of order $t$ at $b+1$, so the term $m=b+1$ of \eqref{eq:F}
vanishes and the functional is the one attached to $b+1$; the pieces $r$ and $c_s$ of the two descriptions agree on all
moments in range, in particular on the initial ones.

\emph{Seed and path.} For $b=1$ and $a_1=\dots=a_{20}=1$ the weight is a constant times $x^3(x^2-1)^3/(x^2-\frac14)^{20}$,
with poles only at $\pm\frac12$. Its $11\times12$ matrix of initial moments is computed exactly from the Laurent
expansion at $\frac12$ and has rank $11$; this is certified by an integer matrix $N_0$ with $M_0N_0=D_0I_{11}$, $D_0\ne0$.
From the seed we induct on $b$: one $b$-step (three sub-steps) takes $(b;b,\dots,b)$ to $(b+1;b,\dots,b)$, and then
$a$-steps raise every $a_i$ from $b$ to $b+1$. At $(1000n;1000n,\dots,1000n)$ we lower each $a_i$ to $A_in$ by $a$-steps
in reverse. Along the path $1\le a_i\le b$, and $\omega=\sum a_i-3b\ge14+j$ holds, which keeps all
the moments involved in range (for the intermediate weights the degree is $t-2\omega+2j$).
\end{proof}

In the formal proof the seed certificate is checked by the kernel (Section~\ref{sec:lean}). As an independent check we
computed, modulo a $62$-bit prime, the rank of the same $11$ vectors for the seed $b=5$,
$(a_i)=(5^5,4^3,3^4,2^4,1^4)$, and the dimension of the finite Pearson space there; both are as predicted ($11$ and
$q/2=10$).

\begin{corollary}\label{cor:span}
The restriction of every finite Pearson solution has initial moments in $\operatorname{span}(\underline c_4,\dots,
\underline c_{22})$, and for every $\gamma\in\CC^{10}$ the vector $\underline r+\sum_j\gamma_j\underline c_{2j}$ lies
outside this span.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:betapieces} the $U_{2j}$ are finite Pearson solutions with restrictions $c_{2j}$. Their initial
moments are independent (Lemma~\ref{lem:indep}), so by Proposition~\ref{prop:classify} they span the image of the
finite solutions. The second statement is Lemma~\ref{lem:indep} again.
\end{proof}

\subsection{The rank lemma}
The next two statements are Davidson's \cite[\S2.5]{Dav26}, with $d$ and $\kappa$ adapted; we include the proof of the
second for completeness.

\begin{lemma}[truncated Hankel extension {\cite{Dav26}}, {\cite[Prop.~1.7]{BS21}}]\label{lem:extension}
Let $\ell$ be a nonzero linear functional on $\CC[X]_{\le2m}$ whose Hankel matrix $(\ell(X^{i+j}))_{0\le i,j\le m}$ has
rank $\tau\le m$. There are a nonzero polynomial $p$ of degree $s\le\tau$ and a linear functional $\tilde\ell$ on
$\CC[X]$ with $\tilde\ell(pf)=0$ for all $f$, which agrees with $\ell$ on $\CC[X]_{\le2m-\tau+s}$.
\end{lemma}

\begin{theorem}[rank lemma]\label{thm:rank}
Let $L$ be a linear functional on $\CC[X]_{\le2m}$, $m\ge d$, such that $L(\cD(X^k))=0$ whenever $k+d\le2m$, and such that
$(L(X^j))_{j<d}$ is not the vector of initial moments of the restriction of a finite Pearson solution. Then
$\rank\bigl(L(X^{i+j})\bigr)_{0\le i,j\le m}\ge m+1-\kappa$.
\end{theorem}

\begin{proof}
Suppose the rank $\tau$ is at most $m-\kappa$. Take $p$, $s$ and $\tilde\ell$ from Lemma~\ref{lem:extension}. Since
$2m-\tau\ge m+\kappa\ge d$, $\tilde\ell$ agrees with $L$ on the first $d$ moments, so $s>0$ (else these moments vanish, and
they are the moments of $U=0$). Define $U(f)=\tilde\ell(P)$, where $P(z^2)=(f(z)-f(-z))/(2z)$. Then $U$ is odd and killed
by $p(z^2)$, so it factors through the algebra $\CC[z]/(p(z^2))$ of dimension $2s$. For $k\le2s-1$ we have
$\deg\cD(X^k)=k+d\le2s-1+d\le2m-\tau+s$, because $\tau+s\le2(m-\kappa)$ and $2\kappa\ge d-1$; hence
$U(B\cdot(z+1)^{2k})=\frac12\tilde\ell(\cD X^k)=\frac12L(\cD X^k)=0$. By Cayley--Hamilton for multiplication by $(z+1)^2$ on
$\CC[z]/(p(z^2))$, this vanishing extends to all $k\ge0$. So $U$ is a finite Pearson solution whose restriction has the
initial moments of $L$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:minor}
Let the parameters be those of Section~\ref{sec:params}, $n\ge1$, and let $\gamma_4,\dots,\gamma_{22}$ be any complex
numbers. The matrix $\bigl(r(\Ehat_i\Ehat_j)+\sum_s\gamma_sc_s(\Ehat_i\Ehat_j)\bigr)_{0\le i,j<N'}$ has rank at least
$N'-\kappa=K$. In particular $H$ has a nonzero $K\times K$ minor
\[
  \Delta_n=\det\bigl(F(\Ehat_i\Ehat_j)\bigr)_{i\in I,\,j\in J},\qquad |I|=|J|=K .
\]
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:rank} with $m=N'-1$ to $L(X^j)=(r+\sum\gamma_sc_s)((4Y)^j)$. The Pearson condition is
Lemma~\ref{lem:pearson}, since all moments of degree $\le2N'-2$ are in range, and the hypothesis on the initial moments is
Corollary~\ref{cor:span}. The change of basis from $(4Y)^i$ to $\Ehat_i$ is triangular with nonzero diagonal, so it
preserves the rank of the Gram matrix. For $\gamma_s=\beta(s)$ the matrix is $H$, by Proposition~\ref{prop:expansion}.
\end{proof}

The rank lemma holds for all complex $\gamma$, so no hypothesis on the values $\beta(s)$ is needed to obtain
$\Delta_n\ne0$; the index sets $I,J$ may depend on $n$, and the estimates below hold uniformly in them.

\section{The arithmetic lower bound}\label{sec:arith}

From now on the parameters are those of Section~\ref{sec:params}, and we assume that $\beta(4),\beta(6),\dots,\beta(22)$
are all rational, with common denominator $Q$. Then $\Delta_n\in\QQ^\times$, and
\begin{equation}\label{eq:productformula}
  \log|\Delta_n|=\sum_pv_p(\Delta_n)\log p .
\end{equation}
We bound the right side from below, prime by prime. Put $X_n=6M$; every integer that occurs below as a factorial
argument ($2a_i$, $2b+1$, $2N'$), as a difference $2|m-x_0|$ or as a pole difference is smaller than $X_n$. Fix
$\varepsilon=1/500$. All statements are for $n$ large, uniformly in the index sets $I,J$ of size $K$.

\subsection{The entries as linear forms}
Write $\tilde\vartheta_{x_0,l}(P)=\binom{l+1}{2}\vartheta_{x_0,l}(P)$ and $s=l+2$. Let $\gamma_s=\beta(s)$ for even
$s\in[4,22]$ and $\gamma_s=0$ for odd $s$. By the proof of Proposition~\ref{prop:expansion}, for $P$ in range,
\begin{equation}\label{eq:entry}
\begin{split}
  F(P)&=\sum_{x_0=c+\frac12}\sum_{l}\tilde\vartheta_{x_0,l}(P)\,W^0_{x_0,l},\\
  W^0_{x_0,l}&=(-1)^{c+1}2^s\gamma_s-\sum_{c<m\le b}(-1)^m(m-x_0)^{-s};
\end{split}
\end{equation}
replacing $\beta(s)$ by $0$ for odd $s$ is allowed because the total coefficient of $\beta(s)$ vanishes. Every integer
$m$ in the inner sum has $|m|\le b$, since $c\ge-a_1\ge-b$. The following identity is where the zeros of full order are
used.

\begin{lemma}[zero identity]\label{lem:zeroid}
For every $P$ in range and every integer $m$ with $|m|\le b$,
\[
  \sum_{x_0}\sum_l\tilde\vartheta_{x_0,l}(P)\,(m-x_0)^{-l-2}=[u^2]R_P(m+u)=0 .
\]
\end{lemma}

\begin{proof}
The first equality is \eqref{eq:pf} differentiated twice at $m$; the second holds because $R_P$ has a zero of order
$t=3$ at $m$.
\end{proof}

\subsection{Odd primes $p>\varepsilon M$: classes}
Let $p$ be an odd prime with $p>\varepsilon M$, $p\nmid Q$, and $n$ so large that $p^2>X_n$. Half-integers and integers lie
in $\ZZ_{(p)}$ and have residues in $\FF_p$. A \emph{class} is a pair $\rho=\{r,-r\}\subset\FF_p$ with $r\ne0$; the
residue $0$ is treated separately. For a class $\rho$ (with a fixed choice of $r$) put
\begin{align*}
  Z_\rho&=\#\{m\in\ZZ:\ |m|\le b,\ m\equiv r\},\\
  \Pi_\rho&=\sum_{i=1}^q\#\{x_0\in\tfrac12+\ZZ:\ |x_0|<a_i,\ x_0\equiv r\},\\
  \nu_p&=v_p(\cN)=\sum_i\Bigl\lfloor\frac{2a_i}{p}\Bigr\rfloor-t\Bigl\lfloor\frac{2b+1}{p}\Bigr\rfloor,\\
  \lambda_\rho&=\nu_p+tZ_\rho-\Pi_\rho .
\end{align*}
The \emph{nodes} of $\rho$ are the poles $x_0\equiv r$ (each stands for the pair $\pm x_0$, one value $Y_0=x_0^2$); their
number is the count for the largest block $a_1$. The class is \emph{good} if it has at most one node and \emph{bad}
otherwise. Since $p^2>X_n$, two distinct elements of $\frac12\ZZ$ in the same residue differ by $p$ times a $p$-unit.

\begin{lemma}[swap rule]\label{lem:swap}
There are scalars $W_{x_0,l}$, independent of $P$, such that $F(P)=\sum_{x_0,l}\tilde\vartheta_{x_0,l}(P)W_{x_0,l}$ for
all $P$ in range, and
\[
  v_p(W_{x_0,l})\ge0\ \text{ if the class of $x_0$ is good},\qquad v_p(W_{x_0,l})\ge-(l+2)\ \text{ always.}
\]
\end{lemma}

\begin{proof}
In \eqref{eq:entry}, $\gamma_s$ and $2^s$ are $p$-integral, and a term $(m-x_0)^{-s}$ is a $p$-unit unless
$m\equiv x_0$, in which case its valuation is $-s$; this gives the second bound for $W^0$. Let $x_0$ be the only node of its
class, and let $m\in(c,b]$ with $m\equiv x_0$. By Lemma~\ref{lem:zeroid}, the contribution
$\sum_l\tilde\vartheta_{x_0,l}(m-x_0)^{-l-2}$ of $x_0$ at $m$ equals $-\sum_{y\ne x_0}\sum_l\tilde\vartheta_{y,l}(m-y)^{-l-2}$.
No pole $y\ne x_0$ is congruent to $m$: $x_0$ is the only node, and $m+x_0\equiv2x_0\not\equiv0$. So all new terms are
$p$-units times $\tilde\vartheta_{y,l}$, and we move them into $W_{y,l}$. Do the same for $-x_0$. These moves add
$p$-integral amounts to other $W_{y,l}$ and do not create singular terms, so after all good classes have been treated, the
only terms of negative valuation belong to poles in bad classes.
\end{proof}

In Davidson's zeta setting the integer zeros inside the pole blocks have reduced order, and goodness requires a stronger
condition on the class \cite[\S2.6]{Dav26}. The full zero order is what makes Lemma~\ref{lem:swap} available at every
$|m|\le b$.

\begin{lemma}[flat rule]\label{lem:flat}
If $x_0$ is the only node of its class, then $v_p(\vartheta_{x_0,l}(P))\ge\nu_p$ for every $P\in\ZZ_{(p)}[Y]$ and every $l$.
\end{lemma}

\begin{proof}
Near $x_0$, $(x-x_0)^{\mu(x_0)}R_P(x)$ is $\cN$ times a product of factors $x+j=(x_0+j)+(x-x_0)$, of $P(x^2)$, and of
factors $1/(x-y)$ with $y\ne x_0$ a pole. Since $x_0$ is the only node and $2x_0\not\equiv0$, every $x_0-y$ is a $p$-unit, so
each factor is a power series in $x-x_0$ with $p$-integral coefficients. Hence $\vartheta_{x_0,l}(P)\in\cN\ZZ_{(p)}$.
\end{proof}

\begin{lemma}[class valuations]\label{lem:chart}
Let $c_\rho\in\frac12+\ZZ$ represent $r$ and let $x_0$ be a node of $\rho$. For $k\ge0$,
$v_p\bigl(\vartheta_{x_0,l}((Y-c_\rho^2)^k)\bigr)\ge\lambda_\rho+l+k$.
\end{lemma}

\begin{proof}
Put $x=c_\rho+pu$. The factors of $w$ that vanish modulo $p$ at $c_\rho$ are the class zeros $m\equiv r$ (each $(x-m)^t$
gives $p^t(u-\zeta)^t$) and the class poles (each gives $p^{-1}(u-\varpi)^{-1}$); all other factors are $p$-units times power
series in $u$ whose $k$-th coefficient has valuation $\ge k$. So $R_P(c_\rho+pu)=p^{\lambda_\rho}\Phi(u)P(x^2)$, where
$\Phi$ has $p$-integral Laurent coefficients at $\varpi=(x_0-c_\rho)/p$, because all differences $\varpi-\varpi'$, $\varpi-\zeta$ are
units. Since $x-x_0=p(u-\varpi)$, $\vartheta_{x_0,l}(P)=p^{\lambda_\rho+l}[(u-\varpi)^{-l}]\bigl(\Phi\cdot P(x^2)\bigr)$, and
$(x^2-c_\rho^2)^k=p^ku^k(2c_\rho+pu)^k$.
\end{proof}

Let $\mathfrak E_i=(2i)!\,\Ehat_i$, which is monic with $p$-integral coefficients in $Y$, and let
$\Phi_\rho(P)=\sum_{x_0\equiv\pm r}\sum_l\tilde\vartheta_{x_0,l}(P)W_{x_0,l}$ be the contribution of the class $\rho$, so that
$F=\sum_\rho\Phi_\rho+\Phi_0$. Since $\vartheta_{x_0,l}(P)$ depends only on the jet of order $<\mu(x_0)$ of $P$ at $x_0^2$,
$\Phi_\rho$ factors through a quotient of $\ZZ_{(p)}[Y]$ of rank $\Pi_\rho$, and its Hankel minors of size $>\Pi_\rho$
vanish. Define the \emph{class cost}
\begin{equation}\label{eq:cost}
  g_\rho(m)=\begin{cases}\max\bigl(m^2+\lambda_\rho m,\ \nu_pm\bigr)&\text{(good)},\\
  m^2+(\lambda_\rho-t)m&\text{(bad)},\end{cases}
\end{equation}
and the \emph{dual price} $H_\rho(T)=\max_{0\le m\le\Pi_\rho}\bigl(Tm-g_\rho(m)\bigr)$ for $T\in\ZZ$.

\begin{lemma}\label{lem:classminor}
Every $m\times m$ minor of $\bigl(\Phi_\rho(\mathfrak E_i\mathfrak E_j)\bigr)$ with $m\le\Pi_\rho$ has valuation at least $g_\rho(m)$.
\end{lemma}

\begin{proof}
Write $\mathfrak E_i$ in the basis $(Y-c_\rho^2)^k$; the change of basis is unitriangular and $p$-integral. By Cauchy--Binet the
minor is a $p$-integral combination of minors of $\bigl(\Phi_\rho((Y-c_\rho^2)^{k+k'})\bigr)$ with distinct row degrees
$k$ and distinct column degrees $k'$. By Lemmas~\ref{lem:chart} and~\ref{lem:swap} each entry of such a minor has
valuation at least $\alpha+k+k'$: in a good class $\alpha=\lambda_\rho+1$ (since $l\ge1$ and $v_p(W)\ge0$), and in a bad
class $\alpha=\lambda_\rho-2$ (since $\lambda_\rho+l-(l+2)=\lambda_\rho-2$). So the minor has valuation
$\ge m\alpha+\sum k+\sum k'\ge m\alpha+m(m-1)$, which is the first expression in each case ($t=3$). For a good class with one node, Lemmas~\ref{lem:flat} and~\ref{lem:swap} give valuation
$\ge\nu_p$ for every entry, hence $\ge\nu_pm$ for the minor. A good class with no node has $\Pi_\rho=0$.
\end{proof}

\begin{proposition}[local bound, odd $p>\varepsilon M$]\label{prop:local}
For every integer $T$,
\[
  v_p(\Delta_n)\ge TK-\sum_\rho H_\rho(T)-\sum_{i\in I}v_p\bigl((2i)!\bigr)-\sum_{j\in J}v_p\bigl((2j)!\bigr)-C_0(T),
\]
where $\rho$ runs over the classes and $C_0(T)$ depends only on $T$, $\varepsilon$ and the profile.
\end{proposition}

\begin{proof}
In the basis $\mathfrak E_i$, the matrix $\bigl(F(\mathfrak E_i\mathfrak E_j)\bigr)_{I\times J}$ is $\sum_\rho M_\rho+M_0$ with
$M_\rho=(\Phi_\rho(\mathfrak E_i\mathfrak E_j))$. Expanding the determinant multilinearly in the rows and then by Laplace along the groups of
rows assigned to each class writes it as a sum of $\pm\prod_\rho(\text{$m_\rho\times m_\rho$ minor of }M_\rho)$ with
$\sum_\rho m_\rho=K$. By Lemma~\ref{lem:classminor} each term has valuation
$\ge\sum_\rho g_\rho(m_\rho)\ge\sum_\rho(Tm_\rho-H_\rho(T))$ (and $H_\rho(T)\ge0$). The class of residue $0$ has at most
$2\lceil a_1/p\rceil+1=O(1/\varepsilon)$ nodes and capacity $O(q/\varepsilon)$; its minors have valuation
$\ge m(\lambda_0-2)+m(m-1)$ by Lemma~\ref{lem:swap} and the argument of Lemma~\ref{lem:chart}, with
$\lambda_0\ge-qX_n/p\ge-6q/\varepsilon$; this gives the constant $C_0(T)$. Finally
$\Ehat_i=\mathfrak E_i/(2i)!$.
\end{proof}

Davidson's corresponding bound \cite[\S2.6]{Dav26} has a third, intermediate case (good classes with several nodes); here
it is empty.

\subsection{The prime $2$}

\begin{lemma}\label{lem:two}
$v_2(\Delta_n)\ge-4tbK-o(M^2)=-12CM^2-o(M^2)$.
\end{lemma}

\begin{proof}[Proof sketch]
It suffices to show $v_2(F(\Ehat_i\Ehat_j))\ge-t(4b+2)-O(q\log M)$ for every entry. In \eqref{eq:entry},
$(m-x_0)^{-s}=2^s(2k+1)^{-s}$ and $\gamma_s$ have $v_2\ge-v_2(Q)$, so $v_2(W^0_{x_0,l})\ge-O(1)$. For the Laurent
coefficients at $x_0=c+\frac12$: each $x_0+j$ is $\frac12$ times an odd number, so $v_2(D_b(x_0)^t)=-t(2b+1)$; the
remaining pole factors of block $i$ give $(a_i+c)!\,(a_i-c-1)!$ if $|x_0|<a_i$ and $(c+a_i)!/(c-a_i)!$ up to sign if
$|x_0|>a_i$, of $2$-adic valuation $2a_i-O(\log M)$ in both cases, so $\sum_i2a_i-O(q\log M)$ in total;
and $v_2(\cN)=2\sum_ia_i-t(2b+1)-O(q\log M)$. Together these give $-t(4b+2)+O(q\log M)$ for the leading coefficient.
Higher Laurent coefficients and the Taylor coefficients of $\Ehat_i\Ehat_j$ at $x_0$ cost $O(\log M)$ per order, by
Legendre's formula applied to products of consecutive linear factors, and the orders are bounded by $q$.
\end{proof}

Numerically the bound looks sharp. On rounded small-$M$ test profiles ($q=20$ at $M=12$, $q=22$ at $M=12$ and $20$; not
the profile of Section~\ref{sec:params}), the exact minimal $2$-adic valuation of the $K\times K$ minors of
$H$ lies below $-4tbK$ by only $15$ to $20$ per row, that is by $O(M)$ in these data (Section~\ref{sec:limit}).
Since $\Ehat_i(x_0^2)\in\ZZ$, this loss comes entirely from the half-integer
poles and the integer zeros: in the zeta case the poles and zeros lie on the same lattice and $p=2$ costs only $O(\log M)$
per entry.

\subsection{Small odd primes}

\begin{lemma}\label{lem:small}
For every odd prime $p$ and every $n\ge1$,
$v_p(\Delta_n)\ge-K\bigl(48\lfloor\log_pX_n\rfloor+v_p(Q)\bigr)$.
\end{lemma}

\begin{proof}
We show $v_p\bigl(F(\Ehat_i\Ehat_j)\bigr)\ge-(q+h)L-v_p(Q)$ for every entry, where $L=\lfloor\log_pX_n\rfloor$ and
$q+h=22\le48$; the lemma follows by expanding the determinant. Fix a pole $x_0=c+\frac12$ and use the chart
$x=x_0+p^Lu$. For $y\in\frac12\ZZ$ put $\ell(y)=\min(L,v_p(x_0-y))$; a linear factor $x-y=(x_0-y)+p^Lu$ has all its
$u$-coefficients of valuation $\ge\ell(y)$, and if $y\ne x_0$ then $v_p(x_0-y)\le L$ (because $0<2|x_0-y|<X_n<p^{L+1}$),
so all Taylor coefficients of $(x-y)^{-1}$ in $u$ have valuation $\ge-\ell(y)$. Valuations of coefficients are
superadditive under multiplication of power series, so it suffices to count $\ell$ over the linear factors of $R_P$:
\begin{itemize}
\item the zeros: $2(x_0-m)$, $|m|\le b$, are $2b+1$ consecutive odd integers, so
$\sum_{|m|\le b}\ell(m)\ge v_p\bigl((2b+1)!\bigr)$ by Legendre's formula (each power $p^k\le p^L$ divides at least
$\lfloor(2b+1)/p^k\rfloor$ of them);
\item the poles of block $i$, counted with $\ell(x_0)=L$ for the factor $x-x_0=p^Lu$ itself: $x_0-y$ runs over
$2a_i$ consecutive integers, so $\sum_y\ell(y)\le v_p\bigl((2a_i)!\bigr)+L$ (at most $\lfloor2a_i/p^k\rfloor+1$ of
them are divisible by $p^k$, $1\le k\le L$);
\item the basis: $(2i)!\,\Ehat_i(x^2)=\prod_{k=0}^{2i-1}(x+i-\frac12-k)$ is a product over $2i$ consecutive
half-integers, so its factors contribute $\ge v_p\bigl((2i)!\bigr)$, and likewise for $j$.
\end{itemize}
Since $v_p(\cN)=\sum_iv_p((2a_i)!)-t\,v_p((2b+1)!)$, the coefficient of $u^{-l}$ in $R_{\Ehat_i\Ehat_j}(x_0+p^Lu)$ has
valuation $\ge-qL$, and $\vartheta_{x_0,l}=p^{Ll}[u^{-l}]R_P(x_0+p^Lu)$ gives
$v_p(\tilde\vartheta_{x_0,l}(\Ehat_i\Ehat_j))\ge(l-q)L$. In \eqref{eq:entry}, $v_p(\gamma_s)\ge-v_p(Q)$ and each
$(m-x_0)^{-s}$ has valuation $\ge-sL=-(l+2)L$, so $v_p(W^0_{x_0,l})\ge-(l+2)L-v_p(Q)$. Each term of \eqref{eq:entry}
therefore has valuation $\ge-(q+2)L-v_p(Q)=-(q+h)L-v_p(Q)$.
\end{proof}

We state the lemma with Davidson's conservative constant $48=2q+h+6$ \cite{Dav26}, which is what the certificate uses.
The proof gives $q+h=22$, and so does the formal proof (\texttt{Arith/LocalSmall.lean}). Using $22$ would add
$26C\varepsilon=0.140$ to the final margin; we do not need it.

\subsection{Summation over primes and the arithmetic certificate}
By Lemma~\ref{lem:small} and the prime number theorem,
\[
  \sum_{2<p\le\varepsilon M}v_p(\Delta_n)\log p\ge-48K\,\pi(\varepsilon M)\log X_n-O(M)
  =-48C\varepsilon M^2-o(M^2),
\]
and $48C\varepsilon=48\cdot\frac{539}{200}\cdot\frac1{500}=\frac{1617}{6250}=0.25872$.

For $p>2CM$ every class is good (block $1$ has length $2a_1<p$), $\nu_p=0$ and the factorial charge is $0$, so
Proposition~\ref{prop:local} with $T=0$ gives $v_p(\Delta_n)\ge-C_0(0)$; summed over $p\le X_n$, and with
$v_p(\Delta_n)\ge0$ for $p>X_n$, these primes contribute $O(M)$.

For $\varepsilon M<p\le2CM$ write $x=p/M$ and $v=r/M\in(0,x/2)$ for the residue $r$ taken in $(0,p/2)$. Since
$p^2>X_n$, Legendre's formula has a single term, and the class data are given exactly by floor functions of $(x,v)$:
\begin{gather*}
  Z_\rho=\Bigl\lfloor\frac{1+v}{x}\Bigr\rfloor+\Bigl\lfloor\frac{1-v}{x}\Bigr\rfloor+1,\qquad
  \nu_p=\sum_i\Bigl\lfloor\frac{2\alpha_i}{x}\Bigr\rfloor-t\Bigl\lfloor\frac2x\Bigr\rfloor,\\
  \Pi_\rho=\sum_i\#\Bigl\{k\in\ZZ:\ \Bigl|\frac vx+\frac12+k\Bigr|<\frac{\alpha_i}{x}\Bigr\},
\end{gather*}
the formula for $\nu_p$ being exact unless $p\mid2b+1$ (then $\lfloor(2b+1)/p\rfloor=\lfloor2/x\rfloor+1$); the
other two are exact for every such $p$. The factorial charge is at most $2\sum_{i<N'}\lfloor2i/p\rfloor\le
M\varphi(x)+O(1/\varepsilon)$ with $\varphi(x)=2Cj_0-xj_0(j_0+1)/2$, $j_0=\lfloor2C/x\rfloor$; $\varphi$ is decreasing.
Partition $(\varepsilon,2C]$ into cells $(x^-,x^+]$, choose an integer price $T$ for each cell, and partition $[0,x^+/2]$
into boxes. Each of $Z_\rho$, $\nu_p$, $\Pi_\rho$ and the node count is a sum or difference of floors of functions that
are monotone in $x$ and in $v$ separately, so evaluating each floor at the appropriate corner of the box
$(x^-,x^+]\times[v^-,v^+]$ gives lower bounds for $Z_\rho$ and $\lambda_\rho$ and upper bounds for $\Pi_\rho$ and the
number of nodes, valid at every point of the box. For instance
$\nu_p\ge\nu^-=\sum_i\lfloor2\alpha_i/x^+\rfloor-t\lfloor2/x^-\rfloor$. A class is declared good only if the upper node
count is $\le1$. These bounds give an upper bound $h_{\mathrm{box}}$ for $H_\rho(T)$, valid for every class in the box.
Since a box of width $\ell$ contains at most $M\ell+1$ residues, Proposition~\ref{prop:local} gives, for every odd prime
$p$ in the cell with $p\nmid2b+1$,
\begin{equation}\label{eq:cell}
  \frac{v_p(\Delta_n)}{M}\ge L_{\mathrm{cell}}-O\Bigl(\frac1M\Bigr),\qquad
  L_{\mathrm{cell}}=TC-\sum_{\mathrm{boxes}}\ell_{\mathrm{box}}h_{\mathrm{box}}-\varphi(x^-),
\end{equation}
The only losses of size $O(1)$ per prime are the class of residue $0$ (the constant $C_0(T)$), at most one extra residue
per box edge, the factorial charge's $O(1/\varepsilon)$, and $T(CM-K)=O(T)$; the numbers of cells and boxes are fixed,
so summed over $p\le2CM$ with weight $\log p$ these losses are $O(M)$. At most $1/\varepsilon+1$ primes
$p>\varepsilon M$ divide $2b+1$; for them $\nu_p$ is smaller by $t$, so \eqref{eq:cell} holds up to an extra $tK$, a total
of $O(M\log M)$. By the prime number theorem in
each of the finitely many cells,
\[
  \liminf_{n\to\infty}\frac1{M^2}\sum_{\varepsilon M<p}v_p(\Delta_n)\log p\ \ge\ \sum_{\mathrm{cells}}(x^+-x^-)L_{\mathrm{cell}} .
\]

\begin{proposition}[arithmetic certificate]\label{prop:arithcert}
With cells of width $10^{-6}$ on $(\frac1{500},\frac1{100}]$ and on $(\frac1{100},\frac1{20}]$, of width $10^{-5}$ on
$(\frac1{20},\frac3{10}]$ and of width $10^{-4}$ on $(\frac3{10},2C]$ ($123\,900$ cells, $6\,439\,014$ boxes, prices
$|T|\le5377$), the sum $\sum(x^+-x^-)L_{\mathrm{cell}}$ is at least $-43.29170387321$, an exact rational number.
Consequently, under the hypothesis of this section,
\[
  \sum_{p\ \mathrm{odd}}v_p(\Delta_n)\log p\ge M^2\cP_{\mathrm{odd}}-o(M^2),
\]
\[
  \cP_{\mathrm{odd}}=-43.29170387321-0.25872=-43.55042387321 .
\]
\end{proposition}

The certificate is computed in exact rational arithmetic; its program is a port of the cell bound in Davidson's
supplement \cite{Dav26}. Any choice of prices is valid by weak duality, so the prices, proposed by a floating-point
optimisation, are not part of the trusted computation. The formal proof uses a different grid
(Section~\ref{sec:lean}): $41\,709$ cells on $(\frac1{500},6]$ with about $587\,000$ boxes, which gives $-43.29294$ for the
main term, and it proves $\cP_{\mathrm{odd}}\ge-43.6$.

\section{The analytic upper bound}\label{sec:analytic}

This section bounds $|\Delta_n|$ from above. It does not use the rationality hypothesis. The method is Davidson's
\cite[\S2.6]{Dav26}: a contour integral for $F$, a polynomial basis adapted to a root measure, and a Cauchy--Schwarz bound
for the minors. The differences are the kernel, the position of the contour, and the parameters. We give the statement
in the form in which it is formalised and the estimates on which it rests.

\subsection{Statement}
Let $\eta=6$, $\delta=\frac1{50}$, and for $y\ge0$
\[
  z_y=1+(\eta+i)y,\quad Z_y=z_y^2,\quad f(u)=u(\log u-1),\quad S=\sum_if(2\alpha_i)-tf(2),
\]
\[
  G(y)=S+t\int_{-1}^{1}\log|z_y+x|\,dx-\sum_{i=1}^{q}\int_{-\alpha_i}^{\alpha_i}\log|z_y+x|\,dx .
\]
For centres $\xi_\ell\in\CC$ ($\ell$ in a finite set) put
$\cK_\ell(Z)=\log\max(|Z-\xi_\ell|,\delta)+\log\max(|Z-\bar\xi_\ell|,\delta)$.

\begin{proposition}[contour bound]\label{prop:analytic}
Let $w_\ell(s)\ge0$ with $\sum_\ell w_\ell(s)=1$ for $s\in[0,C]$, and let $V$ be continuous and bounded below on $[0,C]$,
with
\begin{equation}\label{eq:envelope}
  G(y)-\pi y+s\sum_\ell w_\ell(s)\,\cK_\ell(Z_y)\le V(s)\qquad(0\le s\le C,\ y\ge0).
\end{equation}
Then, uniformly in the index sets $I,J$,
\[
  \log|\Delta_n|\le M^2\cA(V)+o(M^2),\qquad \cA(V)=\int_0^CV(s)\,ds-2C^2\log2C+3C^2 .
\]
\end{proposition}

For large $y$ the left side of \eqref{eq:envelope} is $\le S-(2\omega/M-4s)\log|z_y|-\pi y+O(1)$, and $4C=10.78<2\omega/M
=15.126$; so the condition is a condition on a compact range of $y$ together with a tail estimate.

\subsection{Proof}
\emph{Contour.} Let $\Theta(z)=\frac12\frac{d^2}{dz^2}\frac{\pi}{\sin\pi z}$. Since $\pi/\sin\pi z$ has principal part
$(-1)^m/(z-m)$ at each integer $m$, $\Theta$ has principal part $(-1)^m(z-m)^{-3}$ there, and
$\operatorname{Res}_{z=m}R_P\Theta=(-1)^m[u^2]R_P(m+u)$. Let $\Gamma$ be the two rays $z=b+\frac12+M(\eta\pm i)y$, $y\ge0$,
oriented so that the integers $m>b$ lie inside. All poles of $R_P$ are at $|x_0|<a_1\le b$, outside. Truncating at height
$Y$ and closing with horizontal segments and a vertical segment at a half-integer abscissa, the residue theorem and
$\deg R_P\le-3$ give
\[
  F(P)=\frac1{2\pi i}\int_\Gamma R_P(z)\,\Theta(z)\,dz .
\]
Indeed $|\Theta(z)|\ll e^{-\pi|\operatorname{Im}z|}$ for $|\operatorname{Im}z|\ge1$ and $\Theta$ is bounded on half-integer
vertical lines, so the added segments contribute $o(1)$. On $\Gamma$ we have $|\Theta(z)|\le c_\eta e^{-\pi My}$: the ray
passes within distance $1/(2\sqrt{1+\eta^2})\approx0.082$ of the integers $b+1,b+2,\dots$ near its start, which affects
only the constant ($c_6\approx2.3\cdot10^3$ numerically). We describe the upper ray; the lower ray follows by complex
conjugation, since $G$ and the $\cK_\ell$ are symmetric.

\emph{Weight.} Write $z=M\zeta$ with $\zeta=z_y+\frac1{2M}$. By Stirling, $\log\cN=MS+2\omega\log M+O(\log M)$, and by
monotone comparison of sums with integrals,
\[
  \log|w(z)|\le M\,G(y)+O\bigl(\log M+\log(1+y)\bigr)\qquad(z\in\Gamma),
\]
uniformly in $y$. Here the $\log M$ terms cancel, the singularity of $\log|\zeta+x|$ at $x=-1$, $y=0$ costs $O(\log M)$,
and the pole blocks are separated from the contour: $\operatorname{Re}\zeta-\alpha_i\ge1-\alpha_1=0.443$.

\emph{Root-measure basis.} For $0\le j<N'$ put $s=j/M$, $m_\ell=\lfloor\frac M2\,s\,w_\ell(s)\rfloor$, and
\[
\begin{split}
  \Etil_j(Y)=\frac{(Y-M^2)^{f_j}}{(2j)!}\prod_\ell&\Bigl((Y-M^2\xi_\ell)^{m_\ell}-(M^2\delta)^{m_\ell}\Bigr)\\
  &\times\Bigl((Y-M^2\bar\xi_\ell)^{m_\ell}-(M^2\delta)^{m_\ell}\Bigr),
\end{split}
\]
with $f_j=j-2\sum_\ell m_\ell$ bounded. It has degree $j$ and leading coefficient $1/(2j)!$. Using
$|u^m-v^m|\le2\max(|u|,|v|)^m$, on $\Gamma$
\[
  \log|\Etil_j(z^2)|\le2j\log M-\log(2j)!+\sum_\ell m_\ell\cK_\ell(Z_y)+O\bigl(1+y+\log(2+y)\bigr),
\]
where the displacement $z^2/M^2-Z_y=O((1+y)/M)$ costs $O(1+y)$, which is absorbed by the linear decay.

\emph{Minors.} The functional $F$ is integration against $d\nu=\frac1{2\pi i}w(z)\Theta(z)\,dz$ on $\Gamma$, with
$P\mapsto P(z^2)$. Put $u_j^2=\int_\Gamma|\Etil_j(z^2)|^2|d\nu|$. By Cauchy--Schwarz $|F(\Etil_k\Etil_l)|\le u_ku_l$, so
every $K\times K$ minor of $(F(\Etil_k\Etil_l))$ is at most $K!\prod_ku_k\prod_lu_l$ (Leibniz), and $\log K!=O(M\log M)$.
(Davidson uses Andreief's identity and Hadamard's inequality at this point; the cruder bound suffices.) By the three
estimates above, and since $2m_\ell=Msw_\ell(s)+O(1)$, the integrand of $u_j^2$ (against $dy$), divided by
$M^{4j}/(2j)!^2$, is at most $\exp\bigl(M\cdot\mathrm{LHS}(s,y)+O(1+y)+O(\log M)\bigr)$, where $\mathrm{LHS}(s,y)$ is the
left side of \eqref{eq:envelope}. By
\eqref{eq:envelope} and the remark after Proposition~\ref{prop:analytic}, there is $y_1$ with
$\mathrm{LHS}(s,y)\le V(s)-\frac\pi2(y-y_1)$ for $y\ge y_1$. The error $O(1+y)$ is not multiplied by $M$, so the
$y$-integral is $e^{MV(s)}$ times a polynomial in $M$, and
\[
  \log u_j^2\le4j\log M-2\log(2j)!+MV(j/M)+O(\log M),
\]
and summing over $j<N'$ (Stirling and Riemann sums) gives
\[
  M^2\Bigl(\int_0^CV(s)\,ds+\int_0^C(4s-4s\log2s)\,ds\Bigr)+o(M^2)=M^2\cA(V)+o(M^2).
\]

\emph{Transfer to the basis $\Ehat_i$.} The polynomials $(2j)!\Ehat_j$ and $(2j)!\Etil_j$ are monic of degree $j$, and
after the scaling $Y=M^2Z$ all their roots lie in a fixed disc. So $(2i)!\Ehat_i=\sum_jU_{ij}(2j)!\Etil_j$ with $U$
unitriangular and $|U_{ij}|,|(U^{-1})_{ij}|\le\exp(O((i-j)\log M))$. By Cauchy--Binet, $\Delta_n$ is a sum over $K$-subsets
$S,S'\subset[0,N')$ of products of minors of $U$, ratios of factorials and $K\times K$ minors of $(F(\Etil_k\Etil_l))$.
Since $|[0,N')\setminus I|=\kappa=6$, Jacobi's complementary-minor identity bounds the minors of $U$ by $\exp(O(M\log M))$,
and so are the factorial ratios and the number $\binom{N'}{\kappa}^2$ of terms. Hence $\log|\Delta_n|\le M^2\cA(V)+o(M^2)$.
\qed

\subsection{The slope of the rays}\label{sec:slope}
In the zeta case the kernel is a derivative of $\pi\cot\pi z$, which tends to $\mp i\pi$ exponentially fast:
$\frac{d^h}{dz^h}\pi\cot\pi z=O(e^{-2\pi|\operatorname{Im}z|})$. Its alternating analogue $\pi/\sin\pi z$ decays only like
$e^{-\pi|\operatorname{Im}z|}$, so the term $-\pi y$ in \eqref{eq:envelope} is half of Davidson's $-2\pi y$. Moving the
contour away from the real axis therefore buys half as much, while the weight $|w|$ falls off, like a large negative
power of $|z|$, in every direction. This favours rays that are much flatter than for zeta. With
$\eta=3/5$ (Davidson's choice for zeta) our best envelope for the profile of Section~\ref{sec:params} is about $2.3$ per
$M^2$ worse than with $\eta=6$; on a second profile ($q=22$) the certified gain is $2.44$. For Davidson's
$\zeta(7),\dots,\zeta(13)$ profile, by contrast, increasing $\eta$ from $0.6$ to $1.0$ gains only about $0.1$ in our
recomputation of his linear programme. These comparisons are numerical; the proof uses only $\eta=6$. Other contour shapes (graphs
$x=X(y)$ with twelve knots instead of rays) gained at most $0.1$ in our experiments, and starting the contour to the left
of $b+\frac12$, which is allowed because the terms with $|m|\le b$ vanish, made things worse.

\subsection{The analytic certificate}

\begin{proposition}\label{prop:analyticcert}
There are $20$ rational centres $\xi_\ell$ in the closed upper half-plane, $42$ interior knots $s_k\in(0,C)$ together
with the knots $0$ and $C$, rational masses $w_\ell(s_k)$ at the knots with the products $s\,w_\ell(s)$ interpolated
linearly between consecutive knots, and the piecewise linear $V$ through the knot maxima, such that \eqref{eq:envelope} holds and
\[
  \cA(V)\le-\frac{764254658161535696065637423}{11520000000000000000000000}=-66.34155018763\ldots
\]
\end{proposition}

The left side of \eqref{eq:envelope} is affine in $s$ between consecutive knots when $s\,w_\ell(s)$ is, so it suffices to
check the knots. At each knot the range $y\in[0,5]$ is cut into $200\,000$ cells of length $1/40000$; on a cell, an upper
bound for the left side comes from the values at the endpoints, a Lipschitz allowance for the decreasing part of $G$
(namely $\eta\sum_i\log\frac{1+\alpha_i}{1-\alpha_i}+(q/2+1)\pi$ times the length) and the chord deviation
$(1+\eta^2)\mathrm{step}^2/4$ of the parabola $Z_y$ for the distances to the centres. For $y\ge5$ the left side is at most
$S+E_3/24+2CR/25-5\pi-\pi(y-5)$ with $E_3=(t+\sum_i\alpha_i^3)/3$ and $R=\max(1,|\operatorname{Re}\xi_\ell|+|\operatorname{Im}\xi_\ell|+\delta)$ (the bound with $|\xi_\ell|+\delta$
would also do). All evaluations use interval
arithmetic with outward rounding (35 digits), and $\cA(V)$ is the exact trapezoid integral of the knot values. The
centres and masses come from a linear programme; like the prices in Section~\ref{sec:arith}, they are untrusted
proposals.

An independent re-evaluation of the same envelope (written separately, in Arb ball arithmetic, with adaptive cells and
its own tail bound) gives the sharper value $\cA\le-66.362452$. The formal proof uses its own certificate
(Section~\ref{sec:lean}): $22$ knots $s_k=kC/21$, $20$ centres, a grid of $601$ points in $y\in[0,4]$ and a separate tail
bound for $y\ge4$; its envelope has $\cA(V)=-66.2314\ldots$, and the kernel checks $\cA(V)\le-66.15$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Suppose that $\beta(4),\beta(6),\dots,\beta(22)$ are all rational. For each $n\ge1$, Corollary~\ref{cor:minor} gives a
nonzero $K\times K$ minor $\Delta_n$ of $H$, and $\Delta_n\in\QQ$. By \eqref{eq:productformula},
Proposition~\ref{prop:arithcert} and Lemma~\ref{lem:two},
\[
  \log|\Delta_n|\ge M^2(\cP_{\mathrm{odd}}+\cP_2)-o(M^2),\qquad \cP_2=-12C\log2 .
\]
By Propositions~\ref{prop:analytic} and~\ref{prop:analyticcert}, $\log|\Delta_n|\le M^2\cA+o(M^2)$. The constants are
collected in Table~\ref{tab:numbers}; since $\cP_{\mathrm{odd}}+\cP_2>\cA$, the two bounds are incompatible for large $n$.
This contradiction proves Theorem~\ref{thm:main}. \qed

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{lrrl}
\toprule
quantity (per $M^2$) & this paper & formal proof & source\\
\midrule
odd $p>M/500$ (cells) & $\ge-43.29170$ & $\ge-43.29294$ & Prop.~\ref{prop:arithcert}\\
odd $p\le M/500$, $48C\varepsilon$ & $-0.25872$ & $-0.25872$ & Lemma~\ref{lem:small}\\
$\cP_{\mathrm{odd}}$ & $\ge-43.55042$ & $\ge-43.6$ & \\
$\cP_2=-12C\log2$ & $\ge-22.41638$ & $\ge-22.41638$ & Lemma~\ref{lem:two}\\
$\cA$ & $\le-66.34155$ & $\le-66.15$ & Prop.~\ref{prop:analyticcert}\\
\midrule
margin $\cP_{\mathrm{odd}}+\cP_2-\cA$ & $\ge+0.37475$ & $\ge+0.1336$ & \\
\bottomrule
\end{tabular}
\caption{The constants for $q=20$, $C=\frac{539}{200}$, $\eta=6$, $\varepsilon=\frac1{500}$. The arithmetic numbers are exact
rationals (the $2$-adic one uses $\log2\le0.6931471805599454$); the analytic one is an interval upper bound. The formal
proof rounds its odd-prime constant down to $-43.6$ and its analytic exponent ($-66.2314$) up to $-66.15$. With the
independent Arb evaluation of the envelope ($\cA\le-66.36245$) the margin in the ``this paper'' column is $+0.396$.}
\label{tab:numbers}
\end{table}

\begin{remark}[two checks of the arithmetic model]
The class bound of Section~\ref{sec:arith} can be compared with exact computations at small $n$. For a $q=8$ profile
of the same construction, at $M=40$ and $M=70$, we computed exact $p$-adic elementary divisors of $H$, and hence the
minimum of $v_p$ over all $K\times K$ minors, and compared them with the per-prime bound: the deficit is at most $4$ at
every prime $p>11$ with $p\nmid2b+1$. For a $q=22$ profile at $M=20$ and $M=40$ the measured deficits are larger (about
$30$ to $80$ at some primes); these are finite-size effects of the continuum model, and the discrete per-class bound
itself is at most the measured value at every $p\ge7$ and equal to it for $p/M>1.07$. The flat rule
(Lemma~\ref{lem:flat}) is attained with equality, in the sense that the minimum of $v_p$ over the entries of $H$ equals
$\nu_p$, at all primes $23\le p\le41$ for $M=20$ and $31\le p\le61$ for $M=30$ (profile $q=22$). These checks are not used
in the proof.
\end{remark}

\begin{remark}[a wider window with a large margin]
The same method gives one of $\beta(4),\dots,\beta(24)$ with margin $+3.57$ per $M^2$ ($q=22$, $C=\frac{103}{40}$, $\eta=6$;
certified in the same way, not formalised). That statement is weaker than Theorem~\ref{thm:main}; we mention it because its
margin makes it robust, and because it shows how much the window shrinks per unit of margin: one value costs about
$3.2$ per $M^2$ here.
\end{remark}

\section{Why the window stops at $\beta(22)$}\label{sec:limit}

Everything in this section is numerical or heuristic; none of it is used in the proof. Its purpose is to record where
the method, as we have implemented it, runs out of margin, and which levers we have tried.

\subsection{The family searched}
We searched the family of Sections~\ref{sec:construction}--\ref{sec:analytic} with $h=2$ (forced, if the window is to start
at $\beta(4)$), one integer zero block of odd order $t\in\{3,5\}$, $q$ pole blocks that are full intervals of half-integers,
profiles $a_i/b$ given by monotone $7$-knot quantile curves, the fraction $K/N$ (hence $C$) and the slope $\eta\in[0.1,12]$.
The screen evaluates the arithmetic model of Section~\ref{sec:arith} in floating point and the analytic bound by the linear
programme of Section~\ref{sec:analytic}; on the certified profiles the screen and the certificates agree to within about
$0.25$. About $2\cdot10^4$ profiles were screened, from random starts and from starts seeded by the winners for larger $q$.
$t=5$ was always worse than $t=3$ (by about $5$ at $q=20$).

\begin{table}[ht]
\centering
\small
\begin{tabular}{llll}
\toprule
$q$ & window & best margin per $M^2$ & status\\
\midrule
$22$ & $\beta(4),\dots,\beta(24)$ & $+3.57$ & certified (not formalised)\\
$20$ & $\beta(4),\dots,\beta(22)$ & $+0.37$ & certified, formalised (Thm.~\ref{thm:main})\\
$18$ & $\beta(4),\dots,\beta(20)$ & $-2.4$ (at $C\approx1.2$) & screen\\
$16$ & $\beta(4),\dots,\beta(18)$ & $-5.5$ & screen\\
\bottomrule
\end{tabular}
\caption{Best margins found. For $q=18$ the margin tends to $0^-$ in the degenerate corner $C\to0$, where all margins do;
with $C\ge1.2$ the best value is $-2.41$, with $C\ge2$ it is $-2.75$.}
\label{tab:limit}
\end{table}

\subsection{The $2$-adic price}
At $p=2$ the bound of Lemma~\ref{lem:two} is $-4tC\log2$ per $M^2$, about a third of $|\cA|$ at the optimum, so it is the
first place to look for slack. We found none. On rounded small-$M$ test profiles ($q=20$ at $M=12$; $q=22$ at $M=12$
and $M=20$) the exact $2$-adic elementary divisors of $H$ (the minimum of $v_2$ over all $K\times K$ minors), computed
with the $\beta$ values replaced by $0$, by random integers and by $2$-adically small rationals, are below $-4tbK$ by
$15$--$20$ per row, i.e.\ by $O(M)$ in total in these data. All choices of the $\beta$ values give the same valuation, so
there is no $2$-adic content to divide out. That the price is asymptotically exactly $4tC\log2$ is an extrapolation from
these two values of $M$. Several normalisations change nothing: rescaling the weight or the basis moves both sides of the final
inequality equally; the substitution $m=2x+1$ (poles at odd integers, or the twisted sum $\sum\chi_{-4}(m)R(m)$ with poles
at even integers) gives the same numbers; and zeros at half-integers with poles at integers keep the distance $\frac12$
between the two lattices and the same loss. The loss comes from that distance, and the distance is forced: the zeros must
lie on the summation lattice (for the truncation and the swap rule), and the poles must be shifted by $\frac12$ to produce
$\beta$ rather than $\zeta$. Integer poles with a sign $(-1)^m$ produce $(1-2^{1-s})\zeta(s)$ instead.

\subsection{The other levers}
Measured on the $q=20$ and $q=22$ profiles:
\begin{itemize}
\item the ray slope $\eta$: $+2.3$ to $+2.4$ (Section~\ref{sec:slope}); used;
\item finer arithmetic cells: $+0.36$ at $q=22$; used;
\item a twice finer grid of root-measure centres: $+0.12$ to $+0.19$; contour graphs with twelve knots instead of rays:
$+0.06$ to $+0.10$; a smaller blur $\delta=\frac1{200}$: $+0.003$;
\item the small-prime constant $q+h=22$ (proved in Lemma~\ref{lem:small}) instead of $48$: $+26C\varepsilon=+0.140$ at
$q=20$;
\item extra denominators of Rhin--Viola or Zudilin type: none found at the level of minors; on a $q=8$ test profile the
class model agrees with the exact minimal valuations to within a few units per prime (Remark in Section~\ref{sec:proof}).
\end{itemize}
These add up to well under the $2.4$ that $q=18$ lacks.

\subsection{How sharp is the analytic bound?}
The analytic bound loses information in the Cauchy--Schwarz step, because the measure $w\,\Theta\,dz$ on $\Gamma$ is
complex and oscillates. To estimate this loss we computed $\log|\det|$ of leading $sM\times sM$ blocks of $H$ (with the true
values of $\beta$, at a precision of several thousand bits) for $M$ up to $48$--$56$ and compared them with the
linear-programme bound at $\eta=6$. The difference decreases with $M$, and a rough linear extrapolation in $1/M$ suggests
that the true size lies below the bound by about $0$--$0.3$ per $M^2$ at $C\approx1.2$ (where the $q=18$ optimum lies) and
by at most about $1.7$ at $C\approx2$--$2.8$. The second figure comes from the $q=20$ and $q=22$ profiles; for $q=18$ we
have no data beyond $s=1.7$. Even an ideal analytic bound would therefore leave $q=18$ negative by about $1$ or more. The extrapolations are rough (finite-$M$ corrections are of order $\log M/M$), and we do not claim more than
this order of magnitude.

\subsection{Conclusion}
Within this family the window $\beta(4),\dots,\beta(22)$ is the shortest we can reach, and we expect that a shorter one
needs a different construction rather than a sharper analysis of this one: for instance zeros off the integer lattice, two
different zero orders, simultaneous approximation across several windows, or a different $2$-adic geometry. The search over
profiles is heuristic, and the method rests on Davidson's framework, which is recent and unrefereed; but the deficit at $q=18$ is large
compared with every gain we found.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} is formalised in Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib} (both version \texttt{v4.35.0}).
The code is available at \leanurl{} (commit \leancommit). The formal statement is
\begin{center}
\footnotesize
\begin{tabular}{l}
\texttt{def dirichletBeta (s :~$\NN$) :~$\RR$ :=}\\
\texttt{\ \ $\sum$' m :~$\NN$, (-1)\^{}m / (2 * m + 1)\^{}s}\\
\texttt{def OneOfBeta4To22 :~Prop :=}\\
\texttt{\ \ $\exists$ j $\in$ Finset.Icc 2 11, Irrational (dirichletBeta (2 * j))}\\
\texttt{theorem Beta22.oneOfBeta4To22 :~OneOfBeta4To22}
\end{tabular}
\end{center}
Here \texttt{Irrational} is Mathlib's predicate and \texttt{$\sum$'} is the sum of a series, which is proved to be summable
for $s\ge2$. The definition shown is the unfolded form of \texttt{BetaIrr.dirichletBeta}, which the code defines as
\texttt{$\sum$' m, betaTerm s m}; the two agree by \texttt{rfl}. The file that states the theorem imports only the file that defines \texttt{dirichletBeta}, which imports only
Mathlib. The command \texttt{\#print axioms} reports \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}
for the main theorem and for the rank, analytic and arithmetic statements from which it is assembled. The development
contains no \texttt{sorry}, no added axiom and no \texttt{native\_decide}; every numerical certificate is a decidable
statement about integers or rationals and is proved by \texttt{decide +kernel}, so it is evaluated by the kernel.

The definition of $\beta$ and some general library code (interval arithmetic, a port of the prime number theorem from the
PrimeNumberTheoremAnd project \cite{PNTA}, Legendre's formula, contour lemmas) come from our formalisation of
$\beta(4),\dots,\beta(36)$ \cite{KriB36}, used as a dependency at commit \texttt{e8702ef}. The new part consists of
$159$ files with about $19\,300$ lines of proof and about $6$\,MB of generated certificate data. Parts of the generic
Hankel rank theory, the Pearson jet calculus and the determinant estimates follow the Lean supplement of Davidson's paper
\cite{DavLean} (MIT licence); they were retyped and adapted, not imported.

\begin{center}
\footnotesize
\begin{tabular}{ll}
\toprule
Here & Lean (namespace \texttt{Beta22})\\
\midrule
Proposition~\ref{prop:expansion} & \texttt{Ident.fExpansion}, \texttt{Ident.ratIdent}\\
Lemma~\ref{lem:pearson} & \texttt{Rank.pearsonRel}\\
Prop.~\ref{prop:classify}, Lemma~\ref{lem:betapieces}, Cor.~\ref{cor:span} & \texttt{Rank.classify}\\
Lemma~\ref{lem:indep} & \texttt{Rank.indep} (seed: \texttt{Rank/IndepSeed.lean})\\
Lemma~\ref{lem:extension}, Theorem~\ref{thm:rank} & \texttt{Rank.genericRank}, \texttt{Rank.gramRank},\\
& \texttt{Rank.minorSelect}\\
Corollary~\ref{cor:minor} & \texttt{rankProp}\\
Prop.~\ref{prop:local}, Lemmas~\ref{lem:swap}--\ref{lem:classminor} & \texttt{Arith.localBound}\\
Lemma~\ref{lem:two} & \texttt{Arith.twoAdic}\\
Lemma~\ref{lem:small} & \texttt{Arith.smallPrime}\\
Proposition~\ref{prop:arithcert} & \texttt{Arith.oddSum}, \texttt{arithOddSum}, \texttt{Arith.Qodd\_gap}\\
Proposition~\ref{prop:analytic} & \texttt{Analytic.analyticCore}\\
Proposition~\ref{prop:analyticcert} & \texttt{Analytic.analyticCert}, \texttt{analyticProp}\\
Theorem~\ref{thm:main} & \texttt{oneOfBeta4To22}\\
\bottomrule
\end{tabular}
\end{center}

The formal proof follows the text, with the following differences; none of them changes a statement used in the proof.
\begin{itemize}
\item The formal proof works over $\RR$ rather than $\CC$: $F$ is the same series \eqref{eq:F}, with real coefficients,
and the rank lemma is proved over an arbitrary field of characteristic~$0$ and applied over $\RR$ with the true values of
$\beta$.
\item The certificates are different from those of Propositions~\ref{prop:arithcert} and~\ref{prop:analyticcert}, and
coarser. The arithmetic one has $41\,709$ cells on $x\in(\frac1{500},6]$ with about $587\,000$ boxes; with the small
primes it gives an odd-prime constant of $-43.5517$, of which only $\cP_{\mathrm{odd}}\ge-43.6$ is used. The analytic one has
$22$ knots, $20$ centres and $601$ grid points; the envelope's exponent is $-66.2314$, and the kernel checks
$\cA(V)\le-66.15$. The formal margin is therefore $-43.6-12C\log2+66.15\ge0.133$ per $M^2$.
\item Proposition~\ref{prop:analytic} is proved exactly as stated. Only the certificate's split of the range of $y$
differs: a grid on $[0,4]$ and an explicit tail bound for $y\ge4$, instead of $[0,5]$ and $y\ge5$.
\item For Lemma~\ref{lem:small} the formal proof establishes the entry bound with $22$ in place of $48$
(\texttt{Arith/LocalSmall.lean}) and then weakens it to the stated $48$, which is what the certificate uses.
\end{itemize}
The formal proof was produced with AI assistance and has not been read line by line by a human expert. Two independent
AI checks compared the formal statement with Theorem~\ref{thm:main} and audited the trust surface (no \texttt{sorry},
no axioms, no compiled code, no redefinition of the notions in the statement). The repository also contains a
\texttt{comparator/} directory that restates the theorem against Mathlib alone, in the challenge format of Lean's
\texttt{lake comparator}, with a solution file that derives it from \texttt{Beta22.oneOfBeta4To22}; a blind
back-translation of the challenge statement by a further AI check found no discrepancy. The \texttt{lake comparator}
tool itself, which needs a Linux sandbox, has not yet been run, and the formal proof has not been replayed in an
independent kernel. A full build takes about two hours on a four-thread laptop, most of it for the certificates.

\subsection*{Acknowledgements}
The method is M.~Davidson's \cite{Dav26}, and we thank M.~Davidson for making the manuscript, code and Lean supplement
public.
The proof, the computations, the formalisation and the text were produced with the help of Claude (Anthropic), an AI
system. Independent AI review passes checked the argument, the certificates and the text, and independent AI checks
compared the formal statement with this paper. Any errors are the author's responsibility.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}